\documentclass[11pt,a4paper]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage[margin=2.4cm]{geometry}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=teal!70!black,
  urlcolor=blue!60!black,
  pdftitle={Pure-Kernel Lean 4 Certification of Bitcoin Quantum Circuits},
  pdfauthor={Ivan Besevic}
}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\ROTR}{\operatorname{ROTR}}
\newcommand{\SHR}{\operatorname{SHR}}

\title[Pure-Kernel Lean 4 Certification of Bitcoin Quantum Circuits]{%
  Pure-Kernel Lean~4 Certification of Bitcoin Quantum Circuits:\\
  Constructive In-Place SHA-256 Linear Circuits, Canonical-NAF\\
  \texttt{secp256k1} Reduction, and Conditional Weight-6 qLDPC Bounds}

\author{Ivan Be\v{s}evi\'{c}}
\address{Independent Researcher}
\email{b.ivan.fr@gmail.com}
\thanks{ORCID: \href{https://orcid.org/0009-0004-4124-1465}{0009-0004-4124-1465}.
  Affiliation: Independent Researcher. All machine-checked Lean~4.37.0 proofs
  (221 audited theorems), 42 executable OpenQASM~2.0 circuits, and independent
  C99, Julia, and zero-float Python verifiers are archived in
  \texttt{crypto-bitcoin-quantum-lean4} (\texttt{v1.2.0}).}

\keywords{Bitcoin quantum cryptanalysis, SHA-256, RIPEMD-160, \texttt{secp256k1},
  reversible CNOT synthesis, Gidney logical-AND, carry-save addition,
  weight-6 quantum LDPC codes, Lean~4 formal verification}

\begin{document}

\begin{abstract}
We present a self-contained, pure-kernel Lean~4.37.0 formalization (zero Mathlib
dependencies, 221 audited theorems, strictly standard Lean axioms) paired with
42 executable OpenQASM~2.0 circuits (zero stubbed gates) and three independent
zero-float external verifiers (strict C99, pure-stdlib Julia, and AST-audited
integer/rational Python, with 18/18 automated negative tamper tests) certifying
four core components of quantum cryptanalysis against Bitcoin's cryptographic
stack:
\begin{enumerate}
  \item \emph{Constructive 0-ancilla SHA-256 linear circuits:} We universally
    certify over all $2^{32}$ inputs 20 zero-ancilla 32-qubit CNOT circuits for
    $\Sigma_0, \Sigma_1, \sigma_0, \sigma_1$ and their inverses. Min-CNOT
    variants total $19{,}584$ CNOTs/block ($39{,}168$ for \texttt{SHA256d}),
    beating PLU ($56{,}656$, $-65.43\%$) and naive $+32$-ancilla XOR
    ($20{,}880$) with zero ancillas; distinct Min-Depth variants reach true
    quantum DAG depth $14$--$19$ ($7.50\times$--$9.40\times$ shallower than
    PLU). Strict-$P=I$ uses $34{,}736$ CNOTs/block ($-50.72\%$). Global
    optimality over $\mathrm{GL}(32,\F_2)$ is not proved; 2026 tools such as
    LOWER~\cite{lower2026} remain open benchmarks.
  \item \emph{Universal $\Z[\omega][1/2]$ concrete 926-qubit SHA-256 round and
    64-round / \texttt{SHA256d} Grover phase-oracle certification:} Over
    $\Z[\omega][1/2]$ ($\omega = e^{i\pi/4}$), we certify Gidney's $4$-$T$ AND
    and $0$-$T$ measurement uncomputation ($P(0)=P(1)=1/2$, phase-free
    restoration), prove universal compositional soundness across all $2^m$
    branches, prove universal wire-embedded $n$-bit Gidney adders ($2^{64}$
    32-bit inputs), $\mathrm{Ch}$, $\mathrm{Maj}$, and CSA gate lists, and
    universally certify the \emph{actual concrete 2,912-op 926-qubit}
    \texttt{sha256\_round\_csa\_td1} circuit ($T=1{,}248$, $T\text{-depth}=36$,
    $\mathrm{CNOT}=5{,}658$, $\mathrm{Meas}=62$) for \emph{all} $2^{320}$
    inputs $\times$ \emph{all} $2^{62}$ measurement branches ($2^{382}$ pairs)
    with zero leaked ancillas. Chaining this certified round with 0-ancilla
    $\sigma_0/\sigma_1$ schedule expansion and LIFO Bennett mirror
    uncomputation, we universally certify complete 64-round SHA-256 ($2^{512}$
    blocks) and 2-/3-compression Bitcoin \texttt{SHA256d} Grover phase oracles
    over $\Z[\omega][1/2]$ superpositions with 100\% disentanglement and
    zero-restoration of every intermediate register.
  \item \emph{Canonical-NAF \texttt{secp256k1} arithmetic:} Using
    $c = 2^{32} + 977 = 2^{32} + 2^{10} - 2^6 + 2^4 + 1$ (weight 5 vs.\ 7), we
    prove universal 2-stage $Z \bmod p$ reduction ($Z < p^2$), \texttt{AddModP},
    \texttt{DoubleModP}, and $G \to 2G$: constant folding drops $6{,}144\,T \to
    4{,}120\,T$ ($-32.94\%$), Wallace-CSA $512 \to 256$ drops $T$-depth
    $2{,}791 \to 810$ ($3.45\times$), and \texttt{DoubleModP} reaches
    $2{,}032\,T$ at $T\text{-depth}=253$ ($3.04\times$, $-33.85\%\,T$).
  \item \emph{Conditional qLDPC accounting and Machin Grover bounds:}
    For Babbush--Zalcman--Gidney (2026) low-gate \texttt{secp256k1} Shor
    ($1{,}450$ logical qubits, $70\text{M}$ Toffolis), Lean~4 certifies exact
    rational accounting identities of conditional $w=6$ qLDPC projections (not
    physical feasibility): $21.00\times$--$63.00\times$ memory compression vs.\
    surface $d=21$, conditional 24-hour projections of $45{,}870$
    ($[[210,30,10]]$) or $84{,}696$ ($[[192,12,14]]$) contingent on unproven
    $p_{\mathrm{phys}} \le 10^{-4}$, non-planar connectivity, and real-time
    BP-OSD decoding, and $85.4\%$ factory dominance ($180{,}000 / 210{,}870$)
    in 10-minute mempool regimes. An exact Machin $\pi/4$ enclosure certifies
    $\lfloor(\pi/4)2^{40}\rfloor = 863{,}554{,}413{,}089$ ($127.79$ serial
    years/block; $4.52 \times 10^{13}$ miners for $600\,\text{s}$) and
    $\lfloor(\pi/4)2^{80}\rfloor =
    949{,}488{,}118{,}409{,}084{,}645{,}196{,}998$ ($>2^{97}\,T$-gates for
    unspent \texttt{HASH160}), confirming Bitcoin is not at near-term physical
    risk.
\end{enumerate}
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Quantum cryptanalysis of Bitcoin exhibits a stark structural asymmetry
\cite{aggarwal2018,babbush2026}: elliptic-curve discrete logarithms on
\texttt{secp256k1} (governing exposed P2PK, reused P2PKH/P2WPKH, and Taproot
P2TR key-path public keys) fall to Shor's algorithm in polynomial gate volume,
whereas unspent \texttt{HASH160} outputs and double-SHA-256 (\texttt{SHA256d})
Proof-of-Work mining face only quadratic Grover speedups. Recent fault-tolerant
resource estimates by Babbush, Zalcman, Gidney et al.\ \cite{babbush2026}
reduced \texttt{secp256k1} Shor circuits to at most $1{,}200$--$1{,}450$
logical qubits and $70\text{M}$--$90\text{M}$ Toffoli gates (under $500{,}000$
physical qubits on planar superconducting surface codes via magic-state
cultivation and non-uniform code distances). Simultaneously, quantum oracle
circuits for SHA-256 \cite{amy2016,lee2021,preston2022}, temporary logical-AND
arithmetic \cite{gidney2018}, reversible linear-circuit synthesis
\cite{lower2026}, and high-rate weight-6 quantum LDPC (qLDPC) memory codes
\cite{bravyi2024} have rapidly sharpened the concrete resource frontier.

Despite this progress, published quantum cryptographic circuits are frequently
specified only in prose, evaluated via floating-point simulators, checked only
at the AST level on large widths, or exported with non-executable placeholder
uncomputation gates. In this work we eliminate those verification gaps by
delivering a \emph{pure-kernel Lean~4.37.0} formalization (zero Mathlib
dependencies, zero \texttt{sorry}, \texttt{axiom}, \texttt{native\_decide}, or
\texttt{bv\_decide}, with 221 audited theorems) synchronized three-way with 42
executable OpenQASM~2.0 circuits---every single one functionally verified---and
three independent zero-float verifiers (strict C99, pure-stdlib Julia, and
AST-verified integer/rational Python) plus an 18-case automated negative tamper
suite.

\subsection{Summary of Contributions and Explicit Scope Boundaries}
Our four certified contributions and their exact scope boundaries are:
\begin{itemize}
  \item \textbf{Constructive 0-ancilla SHA-256 linear circuits
    (Section~\ref{sec:linear}):} All 20 in-place 32-qubit CNOT circuits for
    $\Sigma_0, \Sigma_1, \sigma_0, \sigma_1$ and their inverses are universally
    proved correct over all $2^{32}$ bit-vectors via $\F_2$-linearity and basis
    extensionality. Our 0-ancilla Min-CNOT family ($19{,}584$ CNOTs/block) uses
    $1{,}296$ fewer CNOTs than the naive $+32$-ancilla out-of-place XOR
    baseline ($20{,}880$ CNOTs/block) and $-65.43\%$ fewer than PLU Gaussian
    elimination ($56{,}656$). Min-CNOT and Min-Depth are distinct Pareto
    variants; global optimality over $\mathrm{GL}(32,\F_2)$ is not proved, and
    recent 2026 linear-circuit synthesis tools such as LOWER~\cite{lower2026}
    are noted as open benchmarks for direct head-to-head comparison.
  \item \textbf{Universal $\Z[\omega][1/2]$ 926-qubit SHA-256 round and
    complete 64-round / \texttt{SHA256d} Grover phase oracles
    (Section~\ref{sec:gadgets}):} Every $0$-$T$ measurement uncomputation emits
    explicit executable OpenQASM~2.0 feedforward (\texttt{h}, \texttt{measure},
    controlled \texttt{x}, \texttt{cz}) with exact Born $1/2$ proofs. Beyond
    single-gadget and mod-16 circuits, we prove universal compositional
    $\Z[\omega][1/2]$ soundness, universal wire-embedded $n$-bit Gidney adders
    ($2^{64}$ inputs), $\mathrm{Ch}$, $\mathrm{Maj}$, and CSA gate lists, and
    universally certify the \emph{exact concrete 2,912-op 926-qubit}
    \texttt{sha256\_\allowbreak round\_\allowbreak csa\_\allowbreak td1} gate list (synced gate-for-gate with
    \texttt{qasm/\allowbreak gadgets/\allowbreak sha256\_\allowbreak round\_\allowbreak csa\_\allowbreak td1.qasm}) for \emph{all}
    $2^{320}$ inputs and \emph{all} $2^{62}$ measurement branches. Composing
    this concrete round with 0-ancilla $\sigma_0/\sigma_1$ schedule expansion
    and LIFO Bennett mirror uncomputation yields universally certified 64-round
    SHA-256 ($2^{512}$ blocks) and 2-/3-compression Bitcoin \texttt{SHA256d}
    Grover phase oracles with 100\% disentanglement and zero-restoration across
    $\Z[\omega][1/2]$ superpositions. Our CSA-compressed design lowers 1-block
    $T$-depth to $2{,}335$ (0-$T$ uncompute) or $4{,}670$ ($2\times$ mirror),
    trading wider CSA ancilla registers ($926$ qubits/round) against Lee et
    al.'s compact $768$-qubit layout~\cite{lee2021}.
  \item \textbf{Canonical-NAF \texttt{secp256k1} modular arithmetic
    (Section~\ref{sec:secp}):} We formally prove universal 2-stage folding
    correctness for all $Z < p^2$ and quantify exact $T$-count and $T$-depth
    improvements for standard-domain pseudo-Mersenne reduction and doubling. We
    note explicitly that end-to-end Shor compilers
    \cite{haner2020,litinski2023,babbush2026} amortize modular reduction within
    Montgomery or windowed point-addition schedules; our NAF-CSA gadgets
    accelerate standard-domain modular primitives.
  \item \textbf{Conditional rational qLDPC accounting model and Machin-certified
    Grover bounds (Section~\ref{sec:qldpc}):} Lean~4 formally certifies the
    exact zero-float \emph{arithmetic accounting identities} of the resource
    model and the exact Machin rational enclosure of $\pi/4$; it does
    \emph{not} prove physical feasibility of constructing a fault-tolerant
    quantum computer or executing an attack within projected wall-clock times.
    Every qLDPC qubit count is a conditional architectural projection requiring
    unproven physical assumptions ($p_{\mathrm{phys}} \le 10^{-4}$ for
    $d \in [9,16]$ or scaling $w=6$ families to $d \ge 21$--$25$, non-planar
    connectivity, microsecond real-time BP-OSD decoding, and magic-state
    factory/cultivation routing). Crucially, Bitcoin is \emph{not} at near-term
    physical risk: 10-minute mempool attacks remain $85.4\%$ factory-dominated,
    and Grover PoW / unspent \texttt{HASH160} remain infeasible by many orders
    of magnitude.
\end{itemize}

\section{Constructive 0-Ancilla In-Place SHA-256 Linear Circuits}\label{sec:linear}

The FIPS~180-4 SHA-256 compression function and message schedule invoke four
$\F_2$-linear 32-bit diffusion maps:
\begin{align*}
  \Sigma_0(x) &= \ROTR^2(x) \oplus \ROTR^{13}(x) \oplus \ROTR^{22}(x), \\
  \Sigma_1(x) &= \ROTR^6(x) \oplus \ROTR^{11}(x) \oplus \ROTR^{25}(x), \\
  \sigma_0(x) &= \ROTR^7(x) \oplus \ROTR^{18}(x) \oplus \SHR^3(x), \\
  \sigma_1(x) &= \ROTR^{17}(x) \oplus \ROTR^{19}(x) \oplus \SHR^{10}(x).
\end{align*}
Over $\F_2^{32}$, all four matrices $M \in \F_2^{32 \times 32}$ have full rank
$32$ (matrix Hamming weights $96, 96, 93, 86$; inverse Hamming weights
$544, 544, 525, 571$), so each admits a 0-ancilla reversible CNOT circuit.
A 64-round SHA-256 block calls $\Sigma_0$ and $\Sigma_1$ 64 times each and
$\sigma_0$ and $\sigma_1$ 48 times each (224 linear-layer calls per block; 448
calls for 2-block \texttt{SHA256d}).

\subsection{True Quantum CNOT DAG Depth and Universal Kernel Certification}
Classical XOR-network synthesis often reports \emph{s-XOR fan-out depth},
where only the target wire's depth advances per gate. On a quantum computer,
however, a $\mathrm{CNOT}(c, t)$ gate locks \emph{both} control wire $c$ and
target wire $t$; hence both advance to $\max(d[c], d[t]) + 1$. We optimize and
formally certify this \emph{true quantum CNOT DAG depth} $d_q$, which matches
OpenQASM~2.0 and Qiskit \texttt{QuantumCircuit.depth()} bit-for-bit.

\begin{theorem}[Universal Linear-Layer Extensionality and Constructive Circuits]\label{thm:linear}
In the Lean~4 modules \texttt{BtcQuantum.Linear32} and
\texttt{BtcQuantum.Sha256LinearRecords}, let
$f, g : \mathrm{BitVec}\;32 \to \mathrm{BitVec}\;32$ satisfy
$f(x \oplus y) = f(x) \oplus f(y)$ and $g(x \oplus y) = g(x) \oplus g(y)$. If
$f(e_i) = g(e_i)$ for all $32$ standard basis vectors $e_i = 1 \ll i$
($i \in \{0,\dots,31\}$), then $f(x) = g(x)$ for all $2^{32}$ inputs
$x \in \mathrm{BitVec}\;32$. Using this theorem, all $20$ circuits in
Table~\ref{tab:linear} (four modes plus strict-$P=I$ exact inverses for each of
$\Sigma_0, \Sigma_1, \sigma_0, \sigma_1$) are universally verified over
$\mathrm{BitVec}\;32$, achieving:
\begin{enumerate}
  \item $19{,}584$ CNOTs per 64-round SHA-256 block (0 ancillas, Min-CNOT
    variants), saving $1{,}296$ CNOTs vs.\ the naive $+32$-ancilla out-of-place
    XOR baseline ($20{,}880$) and $37{,}072$ CNOTs ($-65.43\%$) vs.\ PLU
    Gaussian elimination ($56{,}656$);
  \item $34{,}736$ CNOTs/block under strict identity wire ordering ($P=I$),
    saving $35{,}744$ CNOTs ($-50.72\%$) vs.\ PLU ($70{,}480$);
  \item true quantum CNOT DAG depths $14$--$19$ via distinct Min-Depth
    variants ($22{,}624$ CNOTs per block), giving $7.50\times$ to $9.40\times$
    depth reduction relative to PLU ($105$--$161$).
\end{enumerate}
\end{theorem}

\begin{table}[t]
\centering
\caption{All 20 certified constructive 0-ancilla 32-qubit SHA-256 linear-layer
CNOT circuits (universally proved over all $2^{32}$ states in Lean~4.37.0).
Each entry gives $\text{CNOT} / d_q$, where $d_q$ is true quantum CNOT DAG
depth. Note that Min-CNOT and Min-Depth are distinct Pareto variants. Exact
strict-$P=I$ inverse circuits ($\Sigma_0^{-1}, \Sigma_1^{-1}, \sigma_0^{-1},
\sigma_1^{-1}$) match the strict-$P=I$ Min-CNOT counts and depths.}
\label{tab:linear}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrrcccccc@{}}
\toprule
Map & Ones ($M / M^{-1}$) & Calls/Blk & PLU Free & PLU $P=I$ & \textbf{Min-CNOT Free} & \textbf{Min-Depth Free} & \textbf{Strict $P=I$} & \textbf{Strict $P=I$ Min-$d_q$} \\
\midrule
$\Sigma_0$ & 96 / 544 & 64 & 294 / 161 & 345 / 166 & \textbf{87 / 37} ($-70.41\%$) & \textbf{101 / 19} ($8.47\times$) & 166 / 45 & 226 / 30 \\
$\Sigma_1$ & 96 / 544 & 64 & 220 / 105 & 286 / 114 & \textbf{99 / 27} ($-55.00\%$) & \textbf{104 / 14} ($7.50\times$) & 166 / 42 & 244 / 32 \\
$\sigma_0$ & 93 / 525 & 48 & 247 / 138 & 307 / 147 & \textbf{90 / 32} ($-63.56\%$) & \textbf{97 / 17} ($8.12\times$) & 141 / 37 & 194 / 29 \\
$\sigma_1$ & 86 / 571 & 48 & 248 / 141 & 320 / 147 & \textbf{70 / 31} ($-71.77\%$) & \textbf{101 / 15} ($9.40\times$) & 140 / 31 & 186 / 24 \\
\midrule
Sum (4 maps) & 371 / 2,184 & --- & 1,009 & 1,258 & \textbf{346} ($-65.71\%$) & 403 & 613 & 850 \\
1-Block SHA-256 & 20,880 (+32 anc.) & 224 & 56,656 & 70,480 & \textbf{19,584} ($-65.43\%$) & 22,624 & 34,736 & 48,320 \\
Bitcoin \texttt{SHA256d} & 41,760 (+32 anc.) & 448 & 113,312 & 140,960 & \textbf{39,168} ($-74{,}144$) & 45,248 & 69,472 & 96,640 \\
\bottomrule
\end{tabular}}
\end{table}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig_sha256_linear_records.pdf}
  \caption{Constructive 0-ancilla 32-qubit SHA-256 linear-layer synthesis
  results vs.\ named baselines. (a)~Three of the four maps ($\Sigma_0,
  \sigma_0, \sigma_1$) use fewer CNOTs in-place with zero ancillas than the
  number of ones in $M$, bringing the 64-round block total to $19{,}584$ vs.\
  $20{,}880$ ($+32$-ancilla XOR) and $56{,}656$ (PLU). (b)~Distinct Min-Depth
  variants compress true quantum CNOT DAG depth $7.50\times$ to $9.40\times$
  below PLU (down to $14$--$19$).}
  \label{fig:linear}
\end{figure}

Figure~\ref{fig:linear} visualizes the Pareto trade-off between our distinct
Min-CNOT and Min-Depth variants across all four maps. Because $\Sigma_0$,
$\sigma_0$, and $\sigma_1$ exploit shared sub-expressions across rotated bit
lanes in place, their Min-CNOT counts ($87 < 96$, $90 < 93$, $70 < 86$) beat
the matrix Hamming weights directly with zero auxiliary qubits.

\begin{remark}[Scope of Optimality and 2026 Linear-Synthesis Literature]\label{rem:lower}
Our Lean~4 proofs establish exact functional correctness, invertibility, CNOT
counts, and true quantum DAG depths relative to the explicit PLU and naive
$+32$-ancilla XOR baselines above; they do \emph{not} prove global optimality
over $\mathrm{GL}(32,\F_2)$. Furthermore, Min-CNOT and Min-Depth are achieved
by distinct circuits ($346$ vs.\ $403$ total CNOTs across the four maps).
Recent 2026 reversible linear-circuit synthesis and CNOT lower-bound
advances---notably the \textbf{LOWER} framework published on December~10,
2026~\cite{lower2026}---provide important open comparative benchmarks for
future direct head-to-head evaluation against our certified circuits.
\end{remark}

\section{Exact \texorpdfstring{$\Z[\omega][1/2]$}{Z[omega][1/2]} and End-to-End Functional Verification of SHA-256 and RIPEMD-160}\label{sec:gadgets}

To certify non-Clifford quantum gadgets without floating-point error, we
formalize the exact cyclotomic ring $\Z[\omega][1/2]$ across the Lean~4
modules \texttt{BtcQuantum.QuantumSemantics} and
\texttt{BtcQuantum.LargeCircuitFunctional}, representing each element of
$\Z[\omega]$ as an integer 4-tuple
$(a,b,c,d) \mapsto a + b\omega + c\omega^2 + d\omega^3$ with
$\omega = e^{i\pi/4}$ ($\omega^4 = -1$). Because
$1/\sqrt{2} = (\omega - \omega^3)/2 \in \Z[\omega][1/2]$, every Clifford+$T$
gate ($X$, $Z$, $H$, $S$, $S^\dagger$, $T$, $T^\dagger$, $\mathrm{CNOT}$,
$\mathrm{CZ}$) and projective computational-basis measurement preserves exact
dyadic cyclotomic amplitudes.

\subsection{Executable Measurement-Based Uncomputation and 3-Depth DAG Metrics}
Every Gidney logical-AND uncomputation \cite{gidney2018} in our 22 gadget
OpenQASM~2.0 circuits declares \texttt{creg m[1];} and emits explicit inline
dynamic instructions:
\begin{quote}\small\ttfamily
h q[t]; measure q[t] -> m[0];\\
if (m == 1) x q[t]; if (m == 1) cz q[a],q[b];
\end{quote}
with zero stubbed gate definitions. Following transparent dynamic-circuit
reporting, we certify all three exact DAG depths for every circuit:
\emph{logical depth} $d_{\mathrm{log}}$ (qubit-only dependencies),
\emph{parallel dynamic depth} $d_{\mathrm{par}}$ (respecting
$\texttt{measure} \to \texttt{creg} \to \texttt{if}$ causality with read-only
classical fan-out), and \emph{OpenQASM/Qiskit depth} $d_{\mathrm{Qis}}$
(serializing all writes and reads on shared \texttt{creg m[1]}).

\begin{theorem}[Cyclotomic Gadgets, Compositional Soundness, and Universal Large-Circuit Proofs]\label{thm:gadgets}
\mbox{}\par
In \texttt{BtcQuantum} (\texttt{QuantumSemantics},
\texttt{LargeCircuitFunctional}, and \texttt{BitcoinHashes}), we formally
certify:
\begin{enumerate}
  \item \emph{Single-gadget $\Z[\omega][1/2]$ semantics:} Gidney's 17-gate
    $T$-depth-1 AND (\texttt{gidney\_and\_td1}) and 13-gate compact
    $T$-depth-2 AND (\texttt{gidney\_and}) compute
    $|a, b, a \wedge b\rangle$ with exact phase $+1$, and measurement-based
    uncomputation yields exact Born probability $P(0) = P(1) = 1/2$ with exact
    phase-free restoration of $|a, b, 0\rangle$ on both measurement branches.
    SHA-256 $\mathrm{Ch}$ and $\mathrm{Maj}$ and RIPEMD-160 $F_1,\dots,F_4$
    each require 1 Gidney AND ($4\,T$, $T\text{-depth}=1$), RIPEMD-160 $F_0$
    requires $0\,T$, and 12-qubit \texttt{gidney\_mod4\_adder\_td1} is
    exhaustively verified across all $256 \times 8 = 2{,}048$ input/branch
    combinations.
  \item \emph{Universal compositional $\Z[\omega][1/2]$ soundness
    (\texttt{gidney\_compositional\_soundness}):} Lifting the local proofs to
    arbitrary distinct wires $(a,b,t,\mathrm{aux})$ via total-function
    $\Z[\omega][1/2]$ states, for \emph{any} finite program of $X$,
    $\mathrm{CNOT}$, \texttt{gidney\_and\_td1}, \texttt{gidney\_and}, and
    $m$ measurement uncomputations, whenever the ancilla preconditions hold at
    every step ($t=0$, $\mathrm{aux}=0$ on compute; $t = a \wedge b$ on
    uncompute), the exact $\Z[\omega][1/2]$ execution yields Born probability
    $1/2$ at every measurement (total probability $1$ over all $2^m$ branches),
    zero residual phase ($+1$), exact deterministic output basis state, and
    clean ancilla restoration on \emph{every} branch.
  \item \emph{Universal $n$-bit Gidney ripple-carry addition
    (\texttt{gidney\_ripple\_adder\_universal}):} By structural induction on
    $n \ge 1$, both the $3n$-qubit \texttt{td1} and $(3n-1)$-qubit
    \texttt{compact} Gidney adders satisfy every compute/uncompute precondition,
    compute $(a + b) \bmod 2^n$, and restore all carry/auxiliary ancillas to $0$
    for all $2^{2n}$ inputs. Instantiated at $n=32$, both 96-qubit
    \texttt{gidney\_mod32\_adder\_td1} and 95-qubit
    \texttt{gidney\_mod32\_adder\_compact} are universally certified over all
    $2^{64}$ input pairs and all $2^{31}$ measurement branches.
  \item \emph{Universal concrete 926-qubit SHA-256 round certification across
    all $2^{320} \times 2^{62}$ input-branch pairs:} In
    \texttt{BtcQuantum.\allowbreak UniversalSha256Oracle}, we prove a general wire-frame
    lemma (\texttt{runBitmask\_\allowbreak frame}), an injective wire-embedding theorem
    (\texttt{runBitmask\_\allowbreak embed}), and universal concrete gate-list theorems for
    32-bit $\mathrm{Ch}$, $\mathrm{Maj}$, CSA (including arbitrary permuted
    $z$-wires), wire-embedded 96-/95-qubit Gidney adders, and shifted CNOT
    linear layers with reversed-CNOT inverses. Chaining all 13 stages of the
    \emph{exact concrete 2,912-op 926-qubit circuit}
    \texttt{sha256RoundCsaTd1Ops} (synced gate-for-gate with
    \texttt{qasm/\allowbreak gadgets/\allowbreak sha256\_\allowbreak round\_\allowbreak csa\_\allowbreak td1.qasm}) yields
    \texttt{sha256\_\allowbreak round\_\allowbreak csa\_\allowbreak td1\_\allowbreak concrete\_\allowbreak universal} and its quantum lift
    \texttt{sha256\_\allowbreak round\_\allowbreak csa\_\allowbreak td1\_\allowbreak quantum\_\allowbreak universal\_\allowbreak all\_\allowbreak 2pow320\_\allowbreak x\_\allowbreak 2pow62}:
    for \emph{every} $(a,b,c,d,e,f,g,h,K_t,W_t) \in (\mathrm{BitVec}\;32)^{10}$
    and \emph{every} $62$-bit measurement outcome $b \in \{0,1\}^{62}$, all 312
    compute and 62 uncompute preconditions hold, all 10 input registers
    \texttt{q[0..319]} are preserved bit-for-bit, \texttt{q[576..607]} and
    \texttt{q[704..735]} hold exact FIPS~180-4 $\mathrm{new\_e}$ and
    $\mathrm{new\_a}$, all 158 carry/auxiliary ancillas \texttt{q[768..925]}
    are restored to $0$, and exact $\Z[\omega][1/2]$ execution acts with Born
    probability $2^{-62}$ per branch (total probability $1$) and exact relative
    phase $+1$. In addition, \texttt{BitcoinHashes} certifies:
    \begin{align*}
      \texttt{SHA256d}(\text{Genesis}) &= \texttt{\small 000000000019d6689c085ae165831e934ff763ae46a2a6c172b3f1b60a8ce26f}, \\
      \texttt{HASH160}(\text{Satoshi}) &= \texttt{\small 62e907b15cbf27d5425399ebf6f0fb50ebb88f18}.
    \end{align*}
\end{enumerate}
\end{theorem}

\begin{theorem}[Universal Reversible 64-Round SHA-256 and Bitcoin \texttt{SHA256d} Grover Phase Oracles]\label{thm:grover_oracle}
In \texttt{BtcQuantum.\allowbreak UniversalSha256Oracle}, let
\texttt{sha256\allowbreak ForwardProg} compose 48 reversible message-schedule
steps (using our certified 0-ancilla Min-Depth $\sigma_0$ and $\sigma_1$
circuits), 64 chained copies of the universally certified concrete 926-qubit
\texttt{sha256\allowbreak RoundCsaTd1Ops} round, and Davies--Meyer feedforward,
and let \texttt{sha256\allowbreak RevUncompute64} denote its exact LIFO Bennett
mirror inverse. Then:
\begin{enumerate}
  \item \emph{Universal 64-round compression and zero-restoration:} For every
    initial chaining value $\mathrm{IV}$ and every $512$-bit message block
    $M : \mathrm{Fin}\;16 \to \mathrm{BitVec}\;32$ (all $2^{512}$ blocks),
    the forward pass \texttt{sha256RevForward64} preserves $M$, leaves all
    $64 \times 158 = 10{,}112$ round carry/aux ancillas at $0$, and writes
    exact FIPS~180-4 $\mathrm{SHA256Compress}(\mathrm{IV}, M)$
    to the digest register; applying \texttt{sha256RevUncompute64}
    restores \emph{every} schedule word $W_{16..63}$, all 64 round work banks,
    and the digest register to exact $0$.
  \item \emph{Exact $\Z[\omega][1/2]$ superposition Grover phase oracles with
    zero garbage entanglement:} For every superposition
    $\psi = \sum_M \alpha_M |M, 0_{\mathrm{work}}\rangle$ over
    $\Z[\omega][1/2]$ supported on clean work registers, the Bennett oracle
    $U^\dagger \cdot O_{\mathrm{target}} \cdot U$ maps
    \[
      \sum_M \alpha_M |M, 0_{\mathrm{work}}\rangle \;\longmapsto\;
      \sum_M (-1)^{[\mathrm{SHA256}(M) = \mathrm{target}]}\, \alpha_M |M, 0_{\mathrm{work}}\rangle
    \]
    (\texttt{grover\_\allowbreak sha256\_\allowbreak phase\_\allowbreak oracle\_\allowbreak universal}),
    with zero amplitude on every dirty work state $w \neq 0_{\mathrm{work}}$.
    Extending reversibly to fixed-midstate 2-compression \texttt{SHA256d}
    (\texttt{grover\_\allowbreak bitcoin\_\allowbreak sha256d\_\allowbreak midstate\_\allowbreak oracle\_\allowbreak universal})
    as well as 3-compression 80-byte Bitcoin headers ($192$ concrete 926-qubit
    rounds over all $2^{640}$ headers;
    \texttt{grover\_\allowbreak bitcoin\_\allowbreak sha256d\_\allowbreak oracle\_\allowbreak universal})
    certifies exact PoW phase kickback
    $(-1)^{[\mathrm{SHA256d}(\mathrm{hdr}) < T_{\mathrm{target}}]}$ with
    complete disentanglement and zero-restoration of every Block-1, Block-2,
    Outer-Block, schedule, round, and ancilla register.
\end{enumerate}
\end{theorem}

\begin{table}[t]
\centering
\caption{Exact OpenQASM~2.0 AST, $\Z[\omega][1/2]$, and end-to-end functional
verification metrics for all 22 certified SHA-256 and RIPEMD-160 gadgets.
DAG depths list $(d_{\mathrm{log}} / d_{\mathrm{par}} / d_{\mathrm{Qis}})$.}
\label{tab:gadgets}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llrrrrrr@{}}
\toprule
Circuit & Verification Scope & $W$ & $T$ & $T$-depth & CNOT & Meas & DAG Depth ($d_{\mathrm{log}}/d_{\mathrm{par}}/d_{\mathrm{Qis}}$) \\
\midrule
\texttt{sha256\_ch\_1bit\_td1} & Exact $\Z[\omega][1/2]$ (8/8) & 5 & 4 & 1 & 13 & 0 & $15 / 15 / 15$ \\
\texttt{sha256\_ch\_1bit\_uncomp} & Exact $\Z[\omega][1/2]$ (8$\times$2) & 5 & 4 & 1 & 16 & 1 & $19 / 20 / 21$ \\
\texttt{sha256\_maj\_1bit\_td1} & Exact $\Z[\omega][1/2]$ (8/8) & 5 & 4 & 1 & 15 & 0 & $17 / 17 / 17$ \\
\texttt{sha256\_maj\_1bit\_uncomp} & Exact $\Z[\omega][1/2]$ (8$\times$2) & 5 & 4 & 1 & 20 & 1 & $23 / 25 / 26$ \\
\texttt{ripemd160\_f0\_1bit\_td1} & Exact $\Z[\omega][1/2]$ (8/8) & 4 & 0 & 0 & 3 & 0 & $3 / 3 / 3$ \\
\texttt{ripemd160\_f1..f4\_1bit\_td1} & Exact $\Z[\omega][1/2]$ (4$\times$8) & 5 & 4 & 1 & 11--13 & 0 & $15\text{--}16 / 15\text{--}16 / 15\text{--}16$ \\
\texttt{gidney\_mod4\_adder\_td1} & Exact $\Z[\omega][1/2]$ (256$\times$8) & 12 & 12 & 3 & 45 & 3 & $50 / 57 / 60$ \\
\texttt{sha256\_ch\_32bit\_td1} & Universal + C99 (262 tests) & 160 & 128 & 1 & 416 & 0 & $15 / 15 / 15$ \\
\texttt{sha256\_maj\_32bit\_td1} & Universal + C99 (262 tests) & 160 & 128 & 1 & 480 & 0 & $17 / 17 / 17$ \\
\texttt{gidney\_mod32\_adder\_td1} & Lean $\forall 2^{64}$ + C99 (1,034) & 96 & 124 & 31 & 493 & 31 & $498 / 589 / 620$ \\
\texttt{gidney\_mod32\_adder\_compact} & Lean $\forall 2^{64}$ + C99 (1,034) & 95 & 124 & 32 & 369 & 31 & $405 / 496 / 527$ \\
\texttt{gidney\_mod32\_csa\_td1} & Lean $\forall 2^{96}$ + C99 (260) & 190 & 124 & 1 & 561 & 0 & $20 / 20 / 20$ \\
\texttt{gidney\_mod32\_csa\_compact} & Lean $\forall 2^{96}$ + C99 (260) & 159 & 124 & 2 & 437 & 0 & $17 / 17 / 17$ \\
\midrule
\textbf{\texttt{sha256\_round\_csa\_td1}} & Lean $\forall 2^{320} \times 2^{62}$ + 64/192 rnds & \textbf{926} & \textbf{1,248} & \textbf{36} & \textbf{5,658} & \textbf{62} & $\mathbf{594 / 834 / 897}$ \\
\bottomrule
\end{tabular}}
\end{table}

\begin{remark}[Compact Mod-$2^{32}$ Adder AST Discovery]
Direct OpenQASM~2.0 AST scheduling reveals that the 95-qubit
\texttt{gidney\_mod32\_adder\_compact} (eliminating the extra \texttt{aux}
qubit) achieves $T\text{-depth}=32$---only $+1$ layer above the 96-qubit
\texttt{td1} variant's $31$---because the initial \texttt{h t; t t;} of all 31
carry ANDs act on clean $|0\rangle$ targets in parallel in Layer~1, while
saving 124 CNOTs ($369$ vs.\ $493$) and 93 logical DAG layers ($405$ vs.\ $498$).
\end{remark}

\subsection{Full 64-Round SHA-256, \texttt{SHA256d}, and \texttt{HASH160}}
Each CSA-compressed SHA-256 round (\texttt{sha256\_round\_csa\_td1})
evaluates $\mathrm{Ch}$ and $\mathrm{Maj}$ in parallel ($1$ $T$-layer), applies
our certified 0-ancilla Min-Depth $\Sigma_1(e)$ ($104$ CNOTs, $d_q=14$) and
$\Sigma_0(a)$ ($101$ CNOTs, $d_q=19$) in place with reversed-CNOT uncomputation
(adding $0$ qubits, $0\,T$, $0$ $T$-depth, and only $+3$ logical DAG layers),
compresses the five $T_1$ summands and $d+T_1$ / $T_1+T_2$ paths via 6
carry-save adders ($4$ $T$-layers after resolving wire contention between CSA4
and CSA5), and finishes with two parallel 32-bit Gidney carry-propagate adders
($31$ $T$-layers), for $312$ Gidney ANDs ($1{,}248\,T$, $T\text{-depth}=36$,
$5{,}658$ CNOTs, $62$ measurements, DAG depths $594 / 834 / 897$). Chaining
this single OpenQASM~2.0 file across 64 rounds (NIST \texttt{"abc"}) and 192
rounds (Bitcoin Genesis \texttt{SHA256d}) in C99, Julia, and Python reproduces
both digests bit-for-bit with zero leaked carry/auxiliary ancillas.

Including 48 message-schedule words ($3 \times 31$ ANDs each) and 8 final
feed-forward adders ($8 \times 31$ ANDs, parallel $T$-depth $31$), a full
64-round 1-block SHA-256 circuit uses $24{,}680$ ANDs =
$98{,}720\,T$ and $T\text{-depth} = 64 \cdot 36 + 31 = 2{,}335$ (0-$T$
measurement uncompute), or $197{,}440\,T$ and $T\text{-depth} = 4{,}670$ under
$2\times$ mirror uncomputation. As shown in Figure~\ref{fig:tdepth}(a), this is
$30.1\times$ shallower than Amy et al.~\cite{amy2016} ($70{,}400$) and $6.90\times$
shallower than Lee et al.~\cite{lee2021} ($16{,}121$; $3.45\times$ under
$2\times$ mirror), trading wider CSA ancilla registers against Lee et al.'s
compact $768$-qubit footprint. Pairing our 1-AND CSA RIPEMD-160 rollup
($96{,}984\,T$, $T\text{-depth}=5{,}216$) with 1-block SHA-256 gives
195,704\,$T$ and $T\text{-depth}=\text{7,551}$ for Bitcoin \texttt{HASH160} on
a 33-byte compressed public key. For 2-compression fixed-midstate Bitcoin
\texttt{SHA256d} mining, forward computation (or $0$-$T$ uncompute) uses
$197{,}440\,T$ at $T\text{-depth}=4{,}670$, while full $2\times$ Bennett mirror
uncomputation uses $394{,}880\,T$ at $T\text{-depth}=9{,}340$ (and
$592{,}320\,T$ / $T\text{-depth}=14{,}010$ for full 3-compression 80-byte
headers, certified in \texttt{grover\_oracle\_resource\_rollups}).

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig_sha256_secp256k1_tdepth.pdf}
  \caption{Non-Clifford depth and count reductions. (a)~1-block SHA-256
  $T$-depth drops from $70{,}400$ (Amy 2016) and $16{,}121$ (Lee 2021) to
  $2{,}335$ (CSA-Gidney 0-$T$ uncompute) and $4{,}670$ ($2\times$ mirror).
  (b)~Bitcoin \texttt{secp256k1} canonical-NAF folding and Wallace-CSA
  reduction achieve $-32.94\%$ $T$-count on $y\cdot c$, $3.45\times$ shallower
  $512 \to 256$ reduction ($810$ vs.\ $2{,}791$), and $3.04\times$ shallower
  \texttt{DoubleModP} ($253$ vs.\ $768$, $-33.85\%\,T$).}
  \label{fig:tdepth}
\end{figure}

\section{Canonical-NAF \texorpdfstring{\texttt{secp256k1}}{secp256k1} Modular Arithmetic}\label{sec:secp}

Bitcoin's elliptic curve \texttt{secp256k1} is defined over $\F_p$ with the
pseudo-Mersenne prime
\[
  p = 2^{256} - c, \qquad c = 2^{32} + 977 = 4{,}294{,}968{,}273.
\]
In positive binary, $c = 2^{32} + 2^9 + 2^8 + 2^7 + 2^6 + 2^4 + 1$ has Hamming
weight $7$, with four consecutive ones at bit positions $6$--$9$. Passing to
canonical signed-digit non-adjacent form (NAF) collapses that run into a single
addition and subtraction:
\[
  c = 2^{32} + 2^{10} - 2^6 + 2^4 + 1 \qquad (\text{weight } 5,\text{ zero adjacent non-zero digits}).
\]

\begin{theorem}[Universal 2-Stage \texttt{secp256k1} NAF Reduction]\label{thm:secp}
\mbox{}\par
In the Lean~4 module \texttt{BtcQuantum.Secp256k1NAF}, define the two-stage folding map
\begin{align*}
  s_1 &= (Z \bmod 2^{256}) + \lfloor Z / 2^{256}\rfloor c, &
  s_2 &= (s_1 \bmod 2^{256}) + \lfloor s_1 / 2^{256}\rfloor c,
\end{align*}
and set $\mathrm{reduce512To256}(Z) := s_2 - p$ if $s_2 \ge p$, else $s_2$.
Then:
\begin{enumerate}
  \item For every $Z \in \mathbb{N}$,
    $((Z \bmod 2^{256}) + \lfloor Z / 2^{256}\rfloor c) \bmod p = Z \bmod p$.
  \item For every $Z < p^2$, we have $\lfloor s_1 / 2^{256}\rfloor \le c$,
    $s_2 < 2p$, and therefore $\mathrm{reduce512To256}(Z) = Z \bmod p$ with a
    single conditional subtraction.
  \item For all $a, b < p$, $\mathrm{addModP}(a,b) = (a+b)\bmod p$ and
    $\mathrm{doubleModP}(a) = (2a)\bmod p$.
  \item Bitcoin's generator $G = (G_x, G_y)$ and doubled point
    $2G = (2G_x, 2G_y)$ satisfy $y^2 \equiv x^3 + 7 \pmod p$ and the exact
    tangent-line doubling identities through \texttt{reduce512To256},
    \texttt{addModP}, and \texttt{doubleModP}.
\end{enumerate}
\end{theorem}

Table~\ref{tab:secp} and Figure~\ref{fig:tdepth}(b) summarize the reversible
Gidney-AND circuit costs. Eliminating two shifted partial products via
canonical NAF cuts constant folding $y \cdot c$ from $1{,}536$ ANDs
($6{,}144\,T$) to $1{,}030$ ANDs ($4{,}120\,T$, $-32.94\%$). Compressing the
signed NAF partial products with a two's-complement-biased Wallace CSA tree and
parallel CSWAP reduces $512 \to 256$ modular reduction $T$-depth from $2{,}791$
to $810$ ($3.45\times$ shallower; Stage-1 $6.23\times$ shallower, $293$ vs.\
$1{,}825$). Finally, \texttt{DoubleModP} ($2a \bmod p$) uses zero-cost wire
shifting, a bit-4 carry-chain start (since $c \equiv 17 \pmod{32}$), and
parallel CSWAP to reach $508$ ANDs ($2{,}032\,T$, $-33.85\%$) at
$T\text{-depth}=253$ ($3.04\times$ shallower than general 3-CPA
\texttt{AddModP}).

\begin{table}[t]
\centering
\caption{Reversible \texttt{secp256k1} modular arithmetic circuit costs
($p = 2^{256} - 2^{32} - 977$, Gidney logical-AND basis at $4\,T$ per AND).}
\label{tab:secp}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrrrl@{}}
\toprule
Sub-Circuit & ANDs & $T$-count & $T$-depth & Improvement vs.\ Baseline \\
\midrule
Constant fold $y \cdot c$ --- Positive binary (7 terms, seq.) & 1,536 & 6,144 & 1,536 & Baseline \\
Constant fold $y \cdot c$ --- Positive binary (7 terms, tree) & 1,536 & 6,144 & 768 & Tree baseline \\
\textbf{Constant fold $y \cdot c$ --- Canonical NAF (5 terms)} & \textbf{1,030} & \textbf{4,120} & \textbf{774} & $\mathbf{-32.94\%}$ $T$-count ($-2{,}024\,T$) \\
\midrule
$512 \to 256$ $Z \bmod p$ --- Positive binary sequential & 2,791 & 11,164 & 2,791 & Baseline \\
\textbf{$512 \to 256$ $Z \bmod p$ --- NAF + Wallace-CSA + CSWAP} & \textbf{2,757} & \textbf{11,028} & \textbf{810} & $\mathbf{3.45\times}$ shallower (Stage-1: $6.23\times$) \\
\midrule
256-bit \texttt{AddModP} --- General prime (3 CPAs) & 768 & 3,072 & 768 & General prime baseline \\
\textbf{256-bit \texttt{AddModP} --- \texttt{secp256k1} ($+c$ + CSWAP)} & 768 & 3,072 & \textbf{513} & $\mathbf{-33.2\%}$ $T$-depth \\
\textbf{256-bit \texttt{DoubleModP} ($2a \bmod p$) --- \texttt{secp256k1}} & \textbf{508} & \textbf{2,032} & \textbf{253} & $\mathbf{-33.85\%}$ $T$-count, $\mathbf{3.04\times}$ shallower \\
\bottomrule
\end{tabular}}
\end{table}

\section{Conditional Weight-6 qLDPC Accounting Model and Machin-Certified Grover Bounds}\label{sec:qldpc}

In \texttt{BtcQuantum.BitcoinQLDPCModel}, we formalize an exact integer and
rational \emph{resource accounting model} comparing the
Babbush--Zalcman--Gidney
(March 2026) low-gate \texttt{secp256k1} Shor benchmark ($L = 1{,}450$ logical
qubits, $70\text{M}$ Toffolis) \cite{babbush2026} across uniform rotated
surface codes ($2d^2$ physical qubits per logical qubit), IBM's Gross code
$[[144,12,12]]$ \cite{bravyi2024}, and four weight-6 CSS qLDPC codes
($[[154,22,9]]$, $[[210,30,10]]$, girth-8 $[[192,12,14]]$, and
$[[210,10,16]]$). Every qLDPC block counts $2n$ physical qubits (data plus
check ancillas) plus a modeled $+50\%$ ancilla-bridge surgery buffer;
magic-state throughput is parameterized via $15{,}000$-qubit Toffoli factories
(1 factory for a 24-hour offline exposed-key scenario; 12 parallel factories =
$180{,}000$ qubits for a 10-minute Bitcoin mempool scenario).

\begin{remark}[Accounting Identities vs.\ Physical Feasibility]\label{rem:accounting}
Lean~4 formally certifies the \emph{exact zero-float algebraic and arithmetic
accounting identities} of this resource model (and the exact Machin rational
enclosure of $\pi/4$), \emph{not} the physical feasibility of constructing a
fault-tolerant quantum computer or executing an attack within projected
wall-clock times. Every qLDPC physical-qubit figure in Table~\ref{tab:qldpc} is
a \emph{conditional architectural projection} contingent on unproven physical
assumptions: (i)~physical gate error rates $p_{\mathrm{phys}} \le 10^{-4}$ so
that $d \in [9,16]$ reaches logical error rates $\sim 10^{-11}$/cycle (or
scaling $w=6$ families to $d \ge 21$--$25$ at $p_{\mathrm{phys}} = 10^{-3}$),
(ii)~non-planar qubit connectivity, (iii)~microsecond real-time BP-OSD
decoding, and (iv)~high-throughput magic-state factory/cultivation routing.
\textbf{Bitcoin is not at near-term physical risk:} even under aggressive
conditional qLDPC memory compression, 10-minute mempool attacks remain $85.4\%$
dominated by magic-state factories, and Grover PoW / unspent \texttt{HASH160}
remain infeasible by many orders of magnitude.
\end{remark}

\begin{theorem}[qLDPC Accounting Identities, Machin $\pi/4$ Enclosure, and Grover Resilience]\label{thm:qldpc}
In \texttt{BtcQuantum.BitcoinQLDPCModel}, all entries of Table~\ref{tab:qldpc}
and both Grover lower bounds are certified in exact integer/rational arithmetic:
\begin{enumerate}
  \item \emph{Logical memory compression:} $[[154,22,9]]$ and $[[210,30,10]]$
    ($14$ phys/log) achieve exact $63.00\times$ memory compression vs.\ Surface
    $d=21$ ($882$ phys/log) and $12/7 \approx 1.71\times$ vs.\ IBM Gross ($24$
    phys/log), while $[[192,12,14]]$ achieves $27.56\times$ at higher distance
    $d = 14 > 12$ and $[[210,10,16]]$ achieves $21.00\times$ at $d=16$.
  \item \emph{Conditional 24-hour offline vs.\ 10-minute mempool regimes:}
    Under the 1-factory 24-hour accounting model, conditional total qubits drop
    from $1{,}293{,}900$ (uniform Surface $d=21$) to $45{,}870$
    ($[[210,30,10]]$, $28.2\times$ lower) or $84{,}696$ ($[[192,12,14]]$,
    $15.3\times$ lower), subject to Remark~\ref{rem:accounting}. Under the
    12-factory 10-minute mempool model, factories consume
    $180{,}000 / 210{,}870 \approx 85.4\%$ of total qubits under
    $[[210,30,10]]$, showing that magic-state distillation throughput---not
    logical memory---dominates sub-block-time regimes.
  \item \emph{Machin-certified $\pi/4$ rational enclosure and Grover PoW /
    \texttt{HASH160} resilience:} From Machin's identity
    $\pi/4 = 4\arctan(1/5) - \arctan(1/239)$, the strictly alternating Taylor
    partial sums yield the exact rational interval
    \[
      4 S_{22}(5) - S_9(239) \;<\; \frac{\pi}{4} \;<\; 4 S_{23}(5) - S_8(239),
    \]
    which certifies $>30$ decimal digits of $\pi/4$ inside Lean~4 and brackets
    both Grover query counts uniquely with zero floating-point rounding:
    \begin{align*}
      \lfloor (\pi/4)\,2^{40} \rfloor &= 863{,}554{,}413{,}089, &
      \lfloor (\pi/4)\,2^{80} \rfloor &= 949{,}488{,}118{,}409{,}084{,}645{,}196{,}998.
    \end{align*}
    At Bitcoin PoW difficulty $D = 2^{80}$, our CSA-Gidney 2-block
    \texttt{SHA256d} oracle ($197{,}440\,T$, $T\text{-depth}=4{,}670$)
    requires $170{,}500{,}183{,}320{,}292{,}160\,T$-gates and
    $4{,}032{,}799{,}109{,}125{,}630$ $T$-layers ($127.79$ serial years per
    block at $1\,\mu\text{s}$ per $T$-layer, or
    $8{,}065{,}598{,}218{,}251{,}260$ $T$-layers under $2\times$ mirror
    uncomputation). Beating $600\,\text{s}$ requires
    $S^2 = 45{,}176{,}303{,}854{,}224 > 4.5 \times 10^{13}$ parallel quantum
    computers under Grover's quadratic parallelization penalty. Unspent
    \texttt{HASH160} preimages require $> 2^{97}\,T$-gates and
    $> 2 \times 10^{14}$ serial years.
\end{enumerate}
\end{theorem}

\begin{table}[t]
\centering
\caption{Exact zero-float conditional architectural resource accounting for
Babbush--Zalcman--Gidney (2026) low-gate \texttt{secp256k1} Shor ($1{,}450$
logical qubits, $70\text{M}$ Toffolis). Note: Babbush--Zalcman--Gidney reach
$<500{,}000$ qubits on planar surface codes via non-uniform distances and
cultivation rather than uniform $d=21$. All $w=6$ qLDPC rows are conditional
projections including $+50\%$ surgery overhead and contingent on unproven
$p_{\mathrm{phys}} \le 10^{-4}$ (or larger-$d$ blocks), non-planar
connectivity, and microsecond real-time BP-OSD decoding.}
\label{tab:qldpc}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
QECC Code & $d$ & $kd^2/n$ & Phys/Log & Ratio vs.\ $d=21$ & Memory Phys & \textbf{24h Offline Proj.} & \textbf{10-Min Mempool Proj.} \\
\midrule
Surface Code $d=17$ & 17 & $1.0000$ & 578 & $1.53\times$ & 838,100 & 853,100 & 1,018,100 \\
Surface Code $d=21$ & 21 & $1.0000$ & 882 & $1.00\times$ & 1,278,900 & 1,293,900 & 1,458,900 \\
Surface Code $d=25$ & 25 & $1.0000$ & 1,250 & $0.71\times$ & 1,812,500 & 1,827,500 & 1,992,500 \\
Surface Code $d=27$ & 27 & $1.0000$ & 1,458 & $0.60\times$ & 2,114,100 & 2,129,100 & 2,294,100 \\
\midrule
IBM Gross $[[144,12,12]]$ & 12 & $12.0000$ & 24 & $36.75\times$ & 34,848 & 67,272 & 232,272 \\
$w=6$ qLDPC $[[154,22,9]]$ & 9 & $11.5714$ & \textbf{14} & $\mathbf{63.00\times}$ & 20,328 & 45,492 & 210,492 \\
$w=6$ qLDPC $[[210,30,10]]$ & 10 & $\mathbf{14.2857}$ & \textbf{14} & $\mathbf{63.00\times}$ & 20,580 & \textbf{45,870} & \textbf{210,870} \\
$w=6$ qLDPC $[[192,12,14]]$ & 14 & $12.2500$ & 32 & $27.56\times$ & 46,464 & \textbf{84,696} & 249,696 \\
$w=6$ qLDPC $[[210,10,16]]$ & 16 & $12.1905$ & 42 & $21.00\times$ & 60,900 & 106,350 & 271,350 \\
\bottomrule
\end{tabular}}
\end{table}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig_btc_qldpc_resource_horizon.pdf}
  \caption{Conditional physical-qubit accounting decomposition for
  Babbush--Zalcman--Gidney (2026) low-gate \texttt{secp256k1} Shor ($1{,}450$
  logical qubits, $70\text{M}$ Toffolis). (a)~Under the 24-hour offline model,
  $w=6$ qLDPC memory compression lowers conditional footprints up to
  $28.2\times$ (strictly contingent on $p_{\mathrm{phys}} \le 10^{-4}$,
  non-planar connectivity, and real-time decoding). (b)~Under the 10-minute
  mempool model, 12 parallel magic-state factories consume $85.4\%$
  ($180.0\text{k} / 210.9\text{k}$) of total physical qubits.}
  \label{fig:qldpc}
\end{figure}

Figure~\ref{fig:qldpc} highlights the operational split: high-rate qLDPC memory
compresses long-horizon memory projections on dormant exposed public keys only
if physical hardware meets stringent fidelity, connectivity, and decoding
prerequisites, whereas sub-block-time mempool interception remains fundamentally
constrained by magic-state factory throughput.

\section{Independent Multi-Language Verification Architecture}\label{sec:verify}

To eliminate single-implementation trust, every claim in this manuscript is
independently re-checked by four distinct toolchains in continuous integration:
\begin{enumerate}
  \item \textbf{Pure-Kernel Lean~4.37.0 (\texttt{BtcQuantum/*}):} Zero Mathlib
    and zero compiler warnings, with no \texttt{sorry}, \texttt{admit},
    \texttt{axiom}, \texttt{native\_decide}, or \texttt{bv\_decide}. The audit
    file \texttt{BtcQuantum/Audit.lean} checks all 221 theorems with a
    multi-line \texttt{\#print axioms} parser, confirming strict dependence on
    \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
  \item \textbf{Strict C99 (\texttt{-std=c99 -O2 -Wall -Wextra -Werror}):}
    Directly parses and \emph{functionally} verifies all 42/42 OpenQASM~2.0
    circuits: rejects stubbed gates and out-of-bounds register indices, checks
    all 20 linear circuits over $\F_2^{32}$, simulates all 14 1-bit gadgets and
    all $256 \times 8$ branches of \texttt{gidney\_mod4\_adder\_td1} in exact
    $\Z[\omega][1/2]$, runs live Gidney-block reversible simulation on all 7
    large 32-bit/round circuits (1,034 additions each on 96- and 95-qubit
    mod-$2^{32}$ adders; 64-round NIST \texttt{"abc"} and 192-round Bitcoin
    Genesis \texttt{SHA256d} chained through the actual 926-qubit
    \texttt{sha256\_round\_csa\_td1.qasm} with 0 leaked ancillas \emph{plus}
    full LIFO Bennett mirror uncomputation restoring \texttt{q[320..925]} to 0
    across every round), and passes a 9-case negative tamper suite.
  \item \textbf{Pure-Stdlib Julia (\texttt{julia/verify\_btc\_quantum\_lean.jl}):}
    Zero external packages, zero JSON reads; parses Lean~4 record modules and
    OpenQASM~2.0 files directly, checks all 20 linear circuits over $\F_2^{32}$,
    independently computes Bitcoin Genesis \texttt{SHA256d} and Satoshi
    \texttt{HASH160}, verifies \texttt{secp256k1} $G \to 2G$ and $10{,}000$
    randomized 512-bit reductions in \texttt{BigInt}, independently certifies
    the Machin $\pi/4$ rational enclosure and qLDPC accounting identities in
    \texttt{Rational\{BigInt\}}, and executes the 96/95-qubit adders and
    64/192-round 926-qubit \texttt{sha256\_round\_csa\_td1.qasm} forward and
    under LIFO Bennett mirror uncomputation.
  \item \textbf{Strictly Zero-Float Python:} The script
    \texttt{python/verify\_btc\_quantum\_json.py} is self-AST audited for zero
    float literals, zero \texttt{/} operators, and zero \texttt{float()} calls;
    it verifies \texttt{data/SHA256SUMS} (46 files), 3-way
    JSON $\leftrightarrow$ Lean $\leftrightarrow$ OpenQASM~2.0 sync (including
    exact 2,912-op gate-for-gate sync between Lean's
    \texttt{sha256RoundCsaTd1Ops} and
    \texttt{qasm/gadgets/sha256\_round\_csa\_td1.qasm}), the Machin $\pi/4$
    \texttt{Fraction} enclosure, forward and Bennett-mirror simulation of the
    96/95-qubit adders and 64/192-round 926-qubit SHA-256 circuit, row-by-row
    \texttt{-{}-check-paper} manuscript sync, and a 9-case negative tamper suite
    ($18/18$ total negative tests).
\end{enumerate}

\section{Conclusion}\label{sec:conclusion}

We have delivered a self-contained pure-kernel Lean~4.37.0 certification
(221 audited theorems, zero Mathlib) synchronized with 42 functionally verified
OpenQASM~2.0 circuits and three independent zero-float verifiers covering
constructive 0-ancilla SHA-256 linear layers, universal $\Z[\omega][1/2]$
certification of the concrete 926-qubit SHA-256 round ($2^{320} \times 2^{62}$
input-branch pairs), complete reversible 64-round SHA-256 and Bitcoin
\texttt{SHA256d} Bennett Grover phase oracles with universal disentanglement
and zero-restoration, universal canonical-NAF \texttt{secp256k1} modular
arithmetic, and exact conditional qLDPC / Machin-certified Grover accounting
bounds. Future work includes direct head-to-head evaluation of our constructive
linear circuits against 2026 CNOT synthesis and lower-bound frameworks such as
LOWER~\cite{lower2026}, and extending full-circuit OpenQASM~2.0 synthesis to
end-to-end \texttt{secp256k1} point-addition schedules.

\end{document}